\documentclass[11pt]{article}
\usepackage[a4paper,margin=28mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,booktabs,array,xcolor}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\hypersetup{pdftitle={Irrational even beta values in shifted intervals},
 pdfauthor={twinheterodox},pdfcreator={LaTeX},
 pdfsubject={Explicit irrationality counts in intervals with a variable starting index}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem*{previousversion}{\cite[Theorem~1.1]{TshiftV1}}
\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\Zp}{\Z_{(p)}}
\newcommand{\ep}{\mathrm e}
\newcommand{\ch}{\chi_4}
\DeclareMathOperator{\lcm}{lcm}
\DeclareMathOperator{\Res}{Res}
\title{\Large Irrational even beta values in shifted intervals}
\author{twinheterodox\\[2pt]\normalsize Prepared with Codex}
\date{6 November 2026 \quad Version 2}
\begin{document}
\maketitle
\begin{abstract}
For every positive odd integer $m$, we prove that at least one of
\[
 \beta(m+1),\beta(m+3),\ldots,\beta(19m-1)
\]
is irrational, where $\beta$ is the Dirichlet beta function.
More generally, for each positive integer $B$ we give an explicit
constant $C_B$ such that at least $B$ even beta values with indices
between $m+1$ and $C_Bm-1$ are irrational, for every positive odd $m$.
Specific parameter choices give at least two irrational values among
$\beta(2),\beta(4),\ldots,\beta(70)$, at least three through
$\beta(186)$, and at least four through $\beta(360)$.
\end{abstract}
\section{Introduction}\label{sec:introduction}

For $v>1$, let
\[
 \beta(v)=\sum_{j=0}^{\infty}\frac{(-1)^j}{(2j+1)^v}
         =1-\frac1{3^v}+\frac1{5^v}-\cdots
\]
be the Dirichlet beta function. Its values at positive odd integers
are nonzero rational multiples of powers of $\pi$. The arithmetic
of its even values is much less understood. We study how many
irrational even values must occur in an interval whose starting
index is allowed to vary.

\begin{theorem}\label{thm:one}
For every positive odd integer $m$, at least one of
\[
 \beta(m+1),\beta(m+3),\ldots,\beta(19m-1)
\]
is irrational.
\end{theorem}

\noindent\begin{minipage}{\linewidth}
An earlier version of this paper~\cite{TshiftV1} proved
Theorem~\ref{thm:one} with $67$ in place of $19$. More generally,
that paper gave a bound for any prescribed number $B$ of irrational values.
The two statements below compare that general bound with our
improved one.
In both statements, $\varphi$ is Euler's totient function and
$\log$ is the natural logarithm.

\begin{previousversion}
For every positive odd integer $m$ and every integer $B\ge1$,
at least $B$ of
\[
 \beta(m+1),\beta(m+3),\ldots,\beta\bigl(C_B^{(1)}m-1\bigr)
\]
are irrational, where
\[
 D_B^{(1)}=\sum_{d=1}^B\varphi(d),\qquad
 C_B^{(1)}=1+2\left\lceil D_B^{(1)}
                    \left(33+\frac{45}{2}\log B\right)\right\rceil.
\]
\end{previousversion}

\begin{theorem}\label{thm:intervals}
For every positive odd integer $m$ and every integer $B\ge1$,
at least $B$ of
\[
 \beta(m+1),\beta(m+3),\ldots,\beta(C_Bm-1)
\]
are irrational, where
\begin{equation}\label{eq:closed-endpoint}
 D_B=\sum_{\substack{1\le d\le2B-1\\d\text{ odd}}}\varphi(d),
 \qquad
 C_B=1+2\left\lceil D_B\left(9+\frac{40}{9}\log(2B-1)\right)\right\rceil.
\end{equation}
\end{theorem}
\end{minipage}\par\medskip

Both bounds give an upper endpoint linear in the starting
index for each count $B$. For $B=1,2,3$, the multipliers decrease
from $67,197,463$ to $19,85,229$, respectively.
The new rational functions need zeros only on grids with odd
numerators and denominators, and their poles are spaced by $2$
instead of $4$. These choices reduce the numerator degree and
the cost of clearing denominators.

Choosing parameters for particular starting indices and counts
gives the endpoints below. The uniform column uses
Theorem~\ref{thm:intervals}, which gives $19m-1$ when $B=1$.
\begin{center}
\begin{tabular}{@{}rrrr@{}}
\toprule
First even index&\multicolumn{2}{c}{Last even index}&\# irrational values\\
\cmidrule(lr){2-3}
&Specific parameters&Uniform bound&(at least)\\
\midrule
4&54&56&1\\
6&92&94&1\\
8&128&132&1\\
20&352&360&1\\
20&1344&1614&2\\
20&3538&4350&3\\
100&1838&1880&1\\
\bottomrule
\end{tabular}
\end{center}
The rational parameter choices are given in
Section~\ref{sec:endpoints}.
Appendix~\ref{app:optimization} refines the uniform one-value bound
and explains the size of its multiplier.

\subsection{Comparison with earlier results}

Let $I(s)$ count the irrational values among
$\beta(2),\beta(4),\ldots,\beta(s)$. Our earlier paper~\cite{Tcount}
proves, for every even $s\ge160$,
\begin{equation}\label{eq:earlier-count}
 I(s)\ge\left\lfloor
 \pi\sqrt{\frac{2}{135}}\sqrt{\frac{s}{\log s}}
 \right\rfloor.
\end{equation}
To obtain $B$ irrational values starting at $\beta(m+1)$ from
such a count, we must allow for all $(m-1)/2$ preceding values
to be irrational. We therefore need a count of at least
$(m-1)/2+B$. For fixed $B$, reaching this target with
\eqref{eq:earlier-count} requires an endpoint of order
$m^2\log m$: quadratic growth in the starting index, with an
additional logarithmic factor. Theorem~\ref{thm:intervals}
gives linear growth.

For example, the earlier paper also proves the sharper count
$I(3828)\ge10$. At most nine of these irrational values
can have indices below $20$, so at least one of
$\beta(20),\beta(22),\ldots,\beta(3828)$ is irrational.
The present construction reduces this upper endpoint to $352$.
The table compares endpoints guaranteeing one irrational value
from each listed starting index:
\begin{center}
\begin{tabular}{@{}rrrr@{}}
\toprule
First even index&Endpoint from~\cite{Tcount}&Endpoint from~\cite{TshiftV1}&Endpoint here\\
\midrule
4&160&198&54\\
6&364&330&92\\
20&3828&1272&352\\
100&187\,340&6632&1838\\
\bottomrule
\end{tabular}
\end{center}
The column from~\cite{Tcount} follows from the bounds
$I(160)\ge2$, $I(364)\ge3$, $I(3828)\ge10$ and
$I(187\,340)\ge50$. Discarding the first $1$, $2$, $9$ and $49$
even beta values, respectively, leaves at least one irrational
value in each interval.

The column from~\cite{TshiftV1} uses the specific parameter
choices in Section~8.2 of that paper at starting indices $4$
and $6$, and the bound $67m-1$ at $20$ and $100$.
The last column uses the individual parameter choices in
Section~\ref{sec:finite-endpoints}.

Sorokin~\cite[Theorem~S]{S07} treats shifted intervals directly.
For every sufficiently large odd $m$ and every even
$q>100m\log m$, he proves that at least one of
\[
 \beta(m+1),\beta(m+3),\ldots,\beta(m+q-1)
\]
is irrational. Huttner~\cite[Remark~5]{H12} gives the same
conclusion. Taking the smallest allowable $q$ gives an upper
endpoint of order $m\log m$. Theorem~\ref{thm:one} removes
this logarithmic factor and applies to every positive odd $m$.

At the fixed starting index $4$, Krisman~\cite{K26} gives a
shorter interval: at least one of
$\beta(4),\beta(6),\ldots,\beta(36)$ is irrational.
Earlier finite results starting at $\beta(2)$ reached the endpoint
$10$ in Lai and Zhou~\cite[Theorem~6.1]{LZ22}; those one-value
statements are now subsumed by the irrationality of
$\beta(2)$~\cite{OAI26}.

Taking $m=1$ in the present construction also improves the
finite counts in~\cite{Tcount}:
\begin{center}
\begin{tabular}{@{}rrrr@{}}
\toprule
\# irrational values&\multicolumn{3}{c}{Last even index, starting at $2$}\\
\cmidrule(lr){2-4}
(at least)&Endpoint from~\cite{Tcount}&Endpoint from~\cite{TshiftV1}&Endpoint here\\
\midrule
2&160&196&70\\
3&364&462&186\\
4&588&772&360\\
5&1030&1386&554\\
10&3828&5428&2794\\
\bottomrule
\end{tabular}
\end{center}
The column from~\cite{TshiftV1} uses that paper's
Theorem~1.1 with $m=1$.
The specific estimates in~\cite{Tcount} give smaller endpoints.
The last column uses the parameter choices in
Section~\ref{sec:finite-endpoints}.

\subsection{How the proof locates the irrational values}

We construct $B$ sequences of linear forms supported on the
desired interval, whose even upper index we denote by $s$.
The integer $m$ fixes the starting point, and $B$ fixes the count;
the sequence index $n$ tends to infinity. The forms have the shape
\[
 F_{n,b}=q_b(n)+
 \sum_{\substack{m+1\le\nu\le s\\\nu\text{ even}}}
          b^\nu\rho_\nu(n)\beta(\nu),
 \qquad b=1,3,\ldots,2B-1.
\]
Here $q_b(n)$ and $\rho_\nu(n)$ are rational.
If at most $B-1$ of the beta values in the interval were irrational,
a fixed integer combination of the $B$ forms would cancel their coefficients at
every $n$. The resulting sequence would be rational. We arrange
that clearing its denominators gives integers tending to zero,
with infinitely many nonzero terms. A nonzero integer has
absolute value at least $1$, so this is impossible.

To remove the values below $\beta(m+1)$, we differentiate $m-1$
times. For example, normalized second differentiation changes
\[
 \frac{c_i}{(t+2h)^i}
 \quad\hbox{into}\quad
 \binom{i+1}{2}\frac{c_i}{(t+2h)^{i+2}}.
\]
Reflection removes odd indices, leaving $4$ as the first even
exponent. The zeros that control the rational denominators must
survive this operation, so we start with triple zeros. In general,
we pair $(m-1)$st differentiation with zeros of multiplicity $m$.
Krisman~\cite[Sections~2--4]{K26} uses the second-derivative and
triple-zero device in the beta setting and attributes the
differentiation method to Rivoal.

Our poles are spaced by $2$. On a grid $j/b$ with $j$ and $b$
odd, shifting past the $h$th pole changes the alternating sign
by $(-1)^{bh}=(-1)^h$. This sign is the same on every grid,
so the beta coefficients retain their common row.
Zeros are needed only on these odd grids. This reduces the
numerator degree and arithmetic cost that determine the endpoints.
Integer zeros and half-integer poles, equivalent after rescaling
to this parity choice, also occur in~\cite{K26}.

The remaining task is to keep a nonzero rational constant after
elimination. At the seed index $n=1$, each choice of a polynomial
multiplier produces a vector of $B$ rational constants, one for
each grid. We construct $B$ such multipliers and put their vectors
in the columns of a matrix. A Gram representation using independent
polynomials and a positive weight proves that the matrix is
nonsingular. Combining the multipliers therefore lets us prescribe
a seed vector whose last coordinate alone is nonzero. Prime
dilation then propagates that constant to infinitely many indices.
Section~\ref{sec:worked-gram} shows the choice explicitly for two grids.

The polynomial multipliers, grouped denominator argument and
prime-dilation calculation adapt those of~\cite{Tcount}.
The rational-grid and coefficient-elimination framework appears
in Lai and Yu~\cite[Sections~2 and~5]{LY20}, who credit the earlier
elimination method of Fischler, Sprang and Zudilin, and is adapted
to real Dirichlet characters by Kumar and Tosi~\cite[Section~2]{KT26}.
The auxiliary-prime nonvanishing principle is the Archimedean
criterion of Lai and Sprang~\cite[Lemma~2.3]{LS25}.
We supply the arguments needed here.

Section~\ref{sec:construction} defines the functions and forms.
Section~\ref{sec:gram} constructs the seed, and
Sections~\ref{sec:arithmetic}--\ref{sec:dilation} establish
denominator clearing, decay and prime dilation.
Section~\ref{sec:contradiction} gives the contradiction;
Section~\ref{sec:endpoints} chooses the endpoints.
We use elementary prime valuations, standard complex analysis,
Stirling's formula and the prime number theorem.

\section{Rational functions on odd grids}\label{sec:construction}

\subsection{Zeros, poles and differentiation}

Fix a positive odd integer $m$, a count $B\ge1$ and an integer
$r\ge1$. These parameters remain fixed as the positive odd
integer $n$ tends to infinity. Put
\[
 k=m-1,\qquad M=2B-1,\qquad L=2r+1.
\]
The $b$th form will be an alternating sum over the grid $j/b$
with $j$ odd, for $b=1,3,\ldots,M$. We need zeros on these
grids both to remove initial summands and to control the
denominators of the rational constants.
We place the poles at $0,-2,\ldots,-2n$ and the grid zeros in
$(-(2r+2)n,2rn)$. This interval is centered at $-n$ and has
length $2Ln$; $r$ controls how far it extends beyond the poles.

The reduced fraction classes modulo $2$ are
\[
 \Theta=\left\{\frac vd:
 1\le d\le M\text{ odd},\ 1\le v<2d\text{ odd},\ (v,d)=1\right\}.
\]
There are $\varphi(d)$ classes for each $d$, including the single
class $1$ for $d=1$. Thus $|\Theta|=D_B$; write $D=D_B$.
The integer $D$ is odd, since $\varphi(d)$ is even for odd $d>1$.
Each class contributes $Ln$ points to the zero interval, spaced
by $2$. The polynomial $P_n$ below therefore has $DLn$ simple zeros.
Define
\begin{equation}\label{eq:K}
 A_d=(2d)^L\prod_{p\mid d}p^{\lceil L/(p-1)\rceil},
 \qquad K=\prod_{\theta\in\Theta}A_{\operatorname{den}(\theta)}.
\end{equation}
The product over primes supplies the factorial divisibility
proved in Section~\ref{sec:arithmetic}.

Choose an even pole order $a>mDL$. Set
\begin{align}
 P_n(t)&=\prod_{\theta\in\Theta}\prod_{j=0}^{Ln-1}
                      (t-2rn+2j+\theta),\label{eq:P}\\
 \kappa_n&=2^{an}K^{mn}(n!)^{a-mDL},
 &R_n(t)&=\frac{\kappa_nP_n(t)^m}{\prod_{h=0}^n(t+2h)^a}.
 \label{eq:R}
\end{align}
The factorial in $\kappa_n$ balances the growth of the products;
the powers of $2$ and $K$ give
the coefficient divisibility proved in Section~\ref{sec:arithmetic}.
None of these grid zeros is a pole.
The map $\theta\mapsto2-\theta$ preserves $\Theta$, so the root
set is invariant under $t\mapsto-2n-t$. Since $DLn$ and $m$
are odd and $a$ is even,
\[
 P_n(-2n-t)=-P_n(t),\qquad R_n(-2n-t)=-R_n(t).
\]

Multiplication by an integer polynomial will let us adjust the
rational constants of the forms, particularly at the seed index
$n=1$, while retaining all grid zeros. We choose the polynomial
even about $-n$ to preserve reflection.
Section~\ref{sec:gram} constructs such a polynomial $W_n(t)$,
homogeneous in $n,t$ of total degree
\begin{equation}\label{eq:E}
 E=m(D-1).
\end{equation}
Homogeneity will control its scaling at prime indices.
Define
\begin{equation}\label{eq:T-V}
 T_n(t)=W_n(t)R_n(t),\qquad V_n(t)=\frac1{k!}T_n^{(k)}(t).
\end{equation}
Both functions are antisymmetric about $-n$, because $k$ is
even. Every grid zero has multiplicity at least $m=k+1$ in
$T_n$, so $V_n$ still vanishes there. The degree of $T_n$ at
infinity is at most
\[
 -(a-mDL)n-a+E.
\]
Since $a>mDL$ and $L\ge3$, we have $a>E$; the functions are
proper and the sums below converge absolutely.

\subsection{The linear forms}

Write the partial fractions before and after differentiation as
\begin{align}
 T_n(t)&=\sum_{h=0}^n\sum_{i=1}^a
                     \frac{c_{i,h}(n)}{(t+2h)^i},\notag\\
 V_n(t)&=\sum_{h=0}^n\sum_{\nu=m}^{a+k}
                     \frac{A_{\nu,h}(n)}{(t+2h)^\nu}.
 \label{eq:partials}
\end{align}
Differentiation relates their coefficients by
\[
 A_{i+k,h}(n)=\binom{i+k-1}{k}c_{i,h}(n),
 \qquad 1\le i\le a.
\]
The coefficients $A_{\nu,h}$ are zero outside $m\le\nu\le a+k$.
Put
\[
 \rho_\nu(n)=\sum_{h=0}^n(-1)^h A_{\nu,h}(n).
\]
Antisymmetry gives
$A_{\nu,n-h}=(-1)^{\nu+1}A_{\nu,h}$. Since $n$ is odd,
$\rho_\nu=(-1)^\nu\rho_\nu$, and every odd coefficient vanishes.

For odd integers $j$ write $\ch(j)=(-1)^{(j-1)/2}$.
For each odd $b\le M$, put
\[
 F_{n,b}=\sum_{\substack{j\ge1\\j\text{ odd}}}\ch(j)V_n(j/b).
\]
In the term from the pole $-2h$, shift the character index by
$2bh$. Since $b$ is odd, the sign changes by $(-1)^h$.
The omitted initial terms give
\begin{align}
 F_{n,b}&=q_b(n)+
   \sum_{\substack{m+1\le\nu\le a+m-1\\\nu\text{ even}}}
             b^\nu\rho_\nu(n)\beta(\nu),\label{eq:forms}\\
 q_b(n)&=-\sum_{h=0}^n(-1)^h\sum_{\nu=m}^{a+k}A_{\nu,h}(n)b^\nu
                  \sum_{\substack{1\le j<2bh\\j\text{ odd}}}
                             \frac{\ch(j)}{j^\nu}.
 \label{eq:q}
\end{align}
At $m=1$, the exponent-one partial-fraction series converge
conditionally. Only finitely many series are combined, and
their total $\beta(1)$ coefficient is zero; no infinite
rearrangement is involved.

\subsection{A rational criterion for the endpoints}

The positive rational $u$ below bounds the location of the largest
summands, measured beyond $2rn$ in units of $n$. The quantity $U$
bounds the square of the exponential rate after clearing
denominators.

\begin{proposition}\label{prop:criterion}
With the parameters above, let $e_*>\ep$ be rational. Suppose
a positive rational $u$ satisfies
\begin{align}
 f(u)&=\left(\frac{u+2L}{u}\right)^{mD}
       \left(\frac{u+2r}{u+2r+2}\right)^a<1,\label{eq:f}\\
 U&=e_*^{2(a+k)}K^{2m}(u+2L)^{2mDL}2^{2a}
       \left(\frac{(2r)^{2r}}{(2r+2)^{2r+2}}\right)^a<1.
 \label{eq:U}
\end{align}
Then at least $B$ of
$\beta(m+1),\beta(m+3),\ldots,\beta(a+m-1)$ are irrational.
\end{proposition}

The exponent $a+k$ pays for denominators after differentiation.
To finish the criterion, we also need a seed constant that survives
the elimination of the possible irrational values. We will choose
one multiplier $W_n$ shared by all the forms so that
\begin{equation}\label{eq:seed-target}
 (q_1(1),q_3(1),\ldots,q_M(1))=\eta e_B,
 \qquad \eta\in\Q\setminus\{0\}.
\end{equation}
Here $e_B=(0,\ldots,0,1)$ has $B$ coordinates.
The elimination can be performed with nonzero weight on the last
form, so this seed vector retains a nonzero constant.

\section{A Gram matrix for the seed constants}\label{sec:gram}

We construct $B$ candidate multipliers. Each produces a vector of
$B$ seed constants, one for each odd grid. These vectors form
the columns of a rational matrix $\mathcal M$. If $\mathcal M$
is nonsingular, a rational combination of its columns gives
$e_B$; clearing denominators gives the seed vector
\eqref{eq:seed-target} with integer coefficients on the multipliers.
We adapt the Gram representation of~\cite[Section~3]{Tcount},
first showing the choice with two grids.

\subsection{A worked example with two grids}\label{sec:worked-gram}

Take $B=2$, $m=1$, $r=2$ and $a=70$, the parameters that will
give two irrational values through $\beta(70)$. There is no
differentiation, since $k=0$. The grids have $b=1,3$.
We want $q_1(1)=0$ and $q_3(1)=\eta\ne0$. Indeed, for any
possible irrational value $\beta(\nu)$, the fixed combination
$3^\nu F_{n,1}-F_{n,3}$ cancels its coefficient at every $n$.
Its seed constant is then $-\eta\ne0$.

At $n=1$, put $z=t+1$. The two kernels are
\[
 H_1(t)=\frac1z,\qquad
 H_3(t)=\frac1{z-2/3}-\frac1z+\frac1{z+2/3}.
\]
Expansion at $t=0$ gives $q_b(1)=\Res_{t=0}T_1(t)H_b(t)$.
We will choose independent polynomials whose pairwise products,
integrated against one positive weight, give the seed matrix
up to a common sign. The line $z=iy$ lies midway between
the poles $t=0,-2$ and turns every symmetric factor
$z^2-\alpha^2$ into $-(y^2+\alpha^2)$, with fixed sign.
Write $x=y^2$. On this line,
$H_b(-1+iy)=iy\,g_b(x)$, with
\[
 g_1(x)=-\frac1x,\qquad
 g_3(x)=\frac1x-\frac2{x+4/9}.
\]
Multiplying by their common denominator $x(9x+4)$ gives
two independent polynomials,
\[
 h_1(x)=-9x-4,\qquad h_3(x)=4-9x.
\]
To obtain products $h_bh_j$ in the integral, choose multipliers
whose values on this line reproduce the polynomials:
$W_{1,j}(-1+iy)=h_j(y^2)$. Substituting $-(t+1)^2$ for $x$
and homogenizing in $n$ gives
\[
 W_{n,1}(t)=9(t+n)^2-4n^2,\qquad
 W_{n,3}(t)=9(t+n)^2+4n^2.
\]
These are integer polynomials, even about $-n$ and homogeneous
of degree $2$.

Let $\mathcal M$ have rows indexed by the seed constants and
columns indexed by these multipliers. Closing the midpoint
contour clockwise gives $\mathcal M=-\mathcal N$, where
\[
 \mathcal N_{b,j}=\int_{-\infty}^{\infty}
              w(y)h_b(y^2)h_j(y^2)\,dy,\qquad b,j\in\{1,3\},
\]
and the positive weight is
\[
 w(y)=\frac{2^{85}3^{16}}{18\pi}
 \frac{\displaystyle
  \prod_{\alpha\in\{4/3,\,2,\,8/3,\,10/3,\,4,\,14/3\}}
                         (y^2+\alpha^2)}
      {(1+y^2)^{70}}.
\]
The numerator's central zero cancels the kernel pole at $z=0$;
its factor $z^2-4/9$ cancels the paired poles at $z=\pm2/3$.
On the midpoint line, $P_1$ is $-iy$ times a positive product,
since it has seven symmetric root pairs. Multiplying by the
kernel's $iy$ factor removes that sign, and the clockwise
contour supplies the minus sign in $\mathcal M=-\mathcal N$.
Section~\ref{sec:positive-weight} gives the general calculation.

Put $\mu_\ell=\int_{-\infty}^{\infty}w(y)y^{2\ell}\,dy$ for
$\ell=0,1,2$. The matrix is explicitly
\[
 \mathcal N=
 \begin{pmatrix}
 16\mu_0+72\mu_1+81\mu_2&-16\mu_0+81\mu_2\\
 -16\mu_0+81\mu_2&16\mu_0-72\mu_1+81\mu_2
 \end{pmatrix}.
\]
Its determinant is
\[
 \det\mathcal N=5184(\mu_0\mu_2-\mu_1^2)>0.
\]
The inequality is strict Cauchy--Schwarz: $y^2$ is not constant
under the positive weight $w$. The rational combination
\[
 W_n=\mathcal N_{1,3}W_{n,1}-\mathcal N_{1,1}W_{n,3}
\]
has seed vector $(0,\det\mathcal N)^{\mathsf T}$. Its coefficients
are rational because $\mathcal M$ is a matrix of rational residues.
Clearing their fixed denominators gives an integer multiplier
with seed vector $(0,\eta)$, $\eta\ne0$. We now make the same
choice with $B$ independent polynomials.

\subsection{Moving the derivatives onto the kernels}

At $n=1$, the poles are $0$ and $-2$. For a proper rational
function $V$ with these poles and antisymmetric about $-1$, its partial-fraction
coefficients satisfy $A_{\nu,1}=(-1)^{\nu+1}A_{\nu,0}$.
For odd $b\le M$, define
\[
 H_b(t)=\sum_{\substack{1\le j<2b\\j\text{ odd}}}
                           \frac{\ch(j)}{t+j/b}.
\]
Expansion at $0$ and \eqref{eq:q} give
$q_b=\Res_{t=0}V(t)H_b(t)$. If $V=T^{(k)}/k!$, repeated
integration by parts for residues gives
\begin{equation}\label{eq:residue}
 q_b=\Res_{t=0}T(t)\frac{H_b^{(k)}(t)}{k!}.
\end{equation}
The sign is positive because $k$ is even. Transferring the
derivatives to the kernel leaves the numerator of $T$ intact.

Put $c=(m+1)/2$ and $z=t+1$. The central kernel term is
$\ch(b)/z$. The terms at distances $\pm\alpha$,
$\alpha=2j/b$, have equal weights $\ch(b-2j)=\ch(b+2j)$.
On $z=iy$ we therefore have
\[
 \frac{H_b^{(k)}(-1+iy)}{k!}=iy\,g_b(y^2),
\]
where
\begin{equation}\label{eq:g}
 \begin{split}
 g_b(x)={}&\frac{(-1)^c\ch(b)}{x^c}\\
 &-2\sum_{j=1}^{(b-1)/2}\ch(b-2j)
 \frac{\displaystyle\sum_{\ell=0}^{c-1}(-1)^\ell
       \binom m{2\ell+1}\alpha^{m-2\ell-1}x^\ell}
      {(x+\alpha^2)^m},\qquad \alpha=\frac{2j}{b}.
 \end{split}
\end{equation}
This follows by combining $(iy-\alpha)^{-m}+(iy+\alpha)^{-m}$.
For $b=1$ the sum is empty: $g_1=-1/x$ when $m=1$, and
$g_1=1/x^2$ when $m=3$.

\subsection{Independent integer polynomials}

Let $\mathcal A$ be the distinct positive distances in
\eqref{eq:g}. In reduced form they are $v/d$ with $d\le M$
odd, $v$ even and $0<v<d$. Thus
\[
 N=|\mathcal A|=\frac{D-1}{2}.
\]
Use reduced numerators and denominators to define
\begin{equation}\label{eq:Q-h}
 Q(x)=\prod_{v/d\in\mathcal A}(d^2x+v^2),\qquad
 h_b(x)=x^cQ(x)^m g_b(x),\qquad J=mN.
\end{equation}
Each $h_b$ is an integer polynomial of degree at most $J$.
The central term contributes $(-1)^c\ch(b)Q^m$. For a paired
term with $\alpha=v/d$, clearing $(x+\alpha^2)^m$ leaves
the integer numerator coefficients
\[
 -2\ch(b-2j)(-1)^\ell\binom m{2\ell+1}
                  v^{m-2\ell-1}d^{m+2\ell+1}.
\]
After multiplication by $x^c$ and the other factors of $Q^m$,
its degree is at most $c+(c-1)+m(N-1)=mN$.

\begin{lemma}\label{lem:independence}
The polynomials $h_1,h_3,\ldots,h_M$ are linearly independent
over $\R$.
\end{lemma}
\begin{proof}
In a nonzero relation among the $g_b$, choose the largest $b$
with nonzero coefficient. If $b>1$, its pole at
$x=-((b-1)/b)^2$ has exact order $m$ and is absent from every
earlier kernel: it is farther from $0$ than any of their
negative poles. The order is exact because the corresponding
term of $H_b^{(k)}/k!$ has nonzero principal coefficient, and
$x=-z^2$ has nonzero derivative there. If $b=1$, then $g_1$
is nonzero. Thus no relation is possible. Multiplication by
the common denominator preserves independence.
\end{proof}

Homogenize the polynomials to obtain
\begin{align}
 W_{n,b}(t)
 &=n^{2J}h_b\!\left(-\frac{(t+n)^2}{n^2}\right)\notag\\
 &=\sum_{j=0}^J h_{b,j}(-1)^j n^{2J-2j}(t+n)^{2j}.
 \label{eq:W}
\end{align}
They have integer coefficients, are even about $-n$, and
have total degree $E=2J=m(D-1)$, as required in \eqref{eq:E}.
In particular,
\begin{equation}\label{eq:homogeneity}
 W_{p,b}(pt)=p^E W_{1,b}(t).
\end{equation}

\subsection{The common positive weight}\label{sec:positive-weight}

At $n=1$, the symmetric simple roots give
\[
 P_1(t)=z\prod_{\alpha\in\Lambda}(z^2-\alpha^2),
 \qquad z=t+1,\qquad |\Lambda|=\frac{DL-1}{2},
 \qquad\mathcal A\subseteq\Lambda.
\]
All $\alpha$ in $\Lambda$ are positive. Let $\mathcal M_{b,j}$
be the $b$th seed constant associated with $W_{1,j}$.
Every pole of $H_b^{(k)}/k!$ in $(-2,0)$, including the central
pole, has order at most $m$ and is canceled by $P_1^m$.
Thus the product in \eqref{eq:residue} has poles only at $0,-2$.

Close the upward line $t=-1+iy$ by a large right semicircle,
which encloses $0$ clockwise. Since $H_b^{(k)}(t)=O(t^{-m})$,
the integrand has degree at most
$mDL+E-2a-m<-1$ at infinity. The arc tends to zero.
On the midpoint line, $P_1^m$ contributes
$i^m(-1)^{|\Lambda|}y^m$ times a positive product.
The kernel contributes
$iy\,h_b(y^2)/(y^{2c}Q(y^2)^m)$.
Since $2c=m+1$, the powers of $y$ cancel. The clockwise
orientation supplies the final minus sign, giving
\begin{equation}\label{eq:Gram}
 \mathcal M_{b,j}=\frac{\sigma\kappa_1}{2\pi}
       \int_{-\infty}^{\infty}\omega(y)h_b(y^2)h_j(y^2)\,dy,
 \qquad \sigma=(-1)^{c+(DL-1)/2+1},
\end{equation}
where
\[
 \omega(y)=\frac{\displaystyle
                   \prod_{\alpha\in\Lambda}(y^2+\alpha^2)^m}
                  {(y^2+1)^a Q(y^2)^m}.
\]
This weight is strictly positive for all real $y$.
The central singularity has canceled, and the degree estimate
proves absolute convergence. Lemma~\ref{lem:independence}
therefore makes $\sigma\mathcal M$ positive definite: its
quadratic form is the integral of the square of a nonzero
polynomial against this weight.

The entries of $\mathcal M$ are rational by \eqref{eq:residue}.
Solve $\mathcal M\mathbf c=e_B$ over $\Q$ and clear denominators.
This gives integer coefficients $c_j$ and a nonzero rational
$\eta$ such that $\mathcal M\mathbf c=\eta e_B$.
Set
\[
 W_n=\sum_{\substack{1\le j\le M\\j\text{ odd}}}c_j W_{n,j}.
\]
This proves \eqref{eq:seed-target}. The coefficients remain fixed
as $n$ varies, so their sizes do not affect an exponential rate.

\section{Clearing denominators}\label{sec:arithmetic}

\subsection{The progression estimate}

We first clear the coefficients of a single numerator block.
This supplies the divisibility needed when we expand at each pole.
Put $d_n=\lcm(1,\ldots,n)$ and $\delta_n=2d_n$.
For $\theta=v/d\in\Theta$ in lowest terms, consider
\[
 B_\theta(t)=\frac{A_d^n}{(n!)^L}
       \prod_{j=0}^{Ln-1}(t-2rn+2j+v/d).
\]

\begin{lemma}\label{lem:progression}
For every integer $v_0$ and every $\ell\ge0$,
\[
 d_n^\ell[t^\ell]B_\theta(t+v_0)\in\Z.
\]
\end{lemma}
\begin{proof}
Clear $d$ from each factor using $d^{Ln}$ in $A_d^n$.
At an odd prime $q\nmid d$, the constants form a progression
with step $2d$, a unit modulo $q$. Split the $Ln$ factors into
$L$ blocks of $n$. At each level $q^e\le n$, at least
$L\lfloor n/q^e\rfloor$ constants are divisible.
Extracting degree $\ell$ replaces $\ell$ constants by variable
terms, losing at most $\ell$ contributions at that level.
The valuation is at least
\[
 L v_q(n!)-\ell v_q(d_n).
\]
Levels above $n$ can only improve the bound. A term retaining
a zero constant is zero and needs no estimate.

If $q\mid d$, the explicit factor
$q^{n\lceil L/(q-1)\rceil}$ pays for $L v_q(n!)$.
At $q=2$, the polynomial after clearing $d$ has integer
coefficients, and the factor $2^{Ln}$ pays for $L v_2(n!)$.
These bounds prove the claim.
\end{proof}
Products and integer powers preserve this coefficient rule
by convolution.

\subsection{The coefficient bounds}

\begin{proposition}\label{prop:denominators}
For every positive odd $n$,
\begin{align}
 \delta_n^{a-i}c_{i,h}(n)&\in\Z,\label{eq:c-integral}\\
 \delta_n^{a+k-\nu}A_{\nu,h}(n),\
 \delta_n^{a+k-\nu}\rho_\nu(n)&\in\Z,\label{eq:rho-integral}\\
 \delta_n^{a+k}q_b(n)&\in\Z
                       \qquad(b=1,3,\ldots,M).\label{eq:q-integral}
\end{align}
\end{proposition}
\begin{proof}
Write $B_n=K^{mn}P_n^m/(n!)^{mDL}$ and suppress the index $n$
on the coefficients. Expanding at $-2h$ gives
\begin{equation}\label{eq:local-coefficient}
 \begin{split}
 c_{i,h}=\binom nh^a[t^{a-i}]
 \left\{W_n(t-2h)B_n(t-2h)
       \prod_{\ell\ne h}\left(1+\frac{t}{2(\ell-h)}\right)^{-a}
 \right\}.
 \end{split}
\end{equation}
The constant factors from the other poles have product
$2^{an}(h!(n-h)!)^a$, since $a$ is even.
Their cancellation with $\kappa_n$ gives the displayed prefactor.
Each $2(\ell-h)$ divides $\delta_n$. The progression lemma,
the integer coefficients of $W_n$, and the binomial series
prove \eqref{eq:c-integral}.
Formula~\eqref{eq:partials} then gives \eqref{eq:rho-integral},
because $a+k-(i+k)=a-i$.

The finite sums defining $q_b$ may contain prime powers not
covered by $\delta_n$, so individual summands need not be integral
after scaling. We use the surviving zeros to clear them in groups,
as in~\cite[Section~4]{Tcount}.
Fix an odd $j<2bh$ and put
\[
 t_0=j/b-2h,\qquad x_\ell=j/b+2(\ell-h).
\]
The point $t_0$ is a non-pole grid zero in $(-2n,0)$.
Thus $V_n(t_0)=0$ gives
\begin{equation}\label{eq:grouping}
 \sum_\nu\frac{A_{\nu,h}}{x_h^\nu}
       =-\sum_{\ell\ne h}\sum_\nu\frac{A_{\nu,\ell}}{x_\ell^\nu}.
\end{equation}
At a prime $q$ put $v=v_q(\delta_n)$. At most one $x_\ell$
has valuation greater than $v$: the difference of two such
numbers would be the nonzero integer $2(\ell-\ell')$,
which divides $\delta_n$. This argument also applies when
$q$ divides the grid denominator $b$.
From \eqref{eq:rho-integral},
\[
 v_q\!\left(\frac{\delta_n^{a+k}A_{\nu,\ell}}{x_\ell^\nu}\right)
                 \ge\nu\bigl(v-v_q(x_\ell)\bigr).
\]
If $v_q(x_h)\le v$, the left group in \eqref{eq:grouping}
is integral after scaling. Otherwise every group on the right
is integral after scaling, so the left group is too.
Apply this at every prime, and sum the groups with their signs
in \eqref{eq:q}. This proves \eqref{eq:q-integral}.
\end{proof}

The common multiplier is $\delta_n^{a+k}$.
Differentiation shifts an order-$i$ coefficient to order $i+k$,
while its denominator bound remains $\delta_n^{a-i}$.
This explains the additional exponent $k$.

\section{Decay after clearing denominators}\label{sec:decay}

Since $\delta_n^{1/n}\to\ep$, clearing denominators costs an
exponential factor $\ep^{a+k}$. We bound the $n$th-root limsup
of the forms below its reciprocal.

\subsection{The exponential profile}

Every grid summand through $2rn$ vanishes. Write a remaining
point as $2rn+t$, where $t\ge1/M$. The products give
\begin{align*}
 P_n(2rn+t)
 &=\prod_{\theta\in\Theta}2^{Ln}
             \frac{\Gamma((t+\theta)/2+Ln)}{\Gamma((t+\theta)/2)},\\
 \prod_{h=0}^n(2rn+t+2h)
 &=2^{n+1}
      \frac{\Gamma(((2r+2)n+t)/2+1)}{\Gamma((2rn+t)/2)}.
\end{align*}
For $x=t/n$, Stirling's formula gives the profile
\begin{equation}\label{eq:Phi}
 \begin{split}
 \Phi(x)={}&m\log K
   +\frac{mD}{2}\bigl((x+2L)\log(x+2L)-x\log x\bigr)\\
 &-\frac a2\bigl((x+2r+2)\log(x+2r+2)
                    -(x+2r)\log(x+2r)\bigr)+a\log2.
 \end{split}
\end{equation}
Here $0\log0=0$. Since $(a-mDL)+mDL-a=0$, both the
$n\log n$ and linear Stirling terms cancel.

For each fixed $A>0$, uniformly on $1/M\le t\le An$,
\begin{equation}\label{eq:uniform-Stirling}
 \log R_n(2rn+t)=n\Phi(t/n)+O_A(\log n).
\end{equation}
Only the gamma factors in the denominator of $P_n$ can have
bounded arguments. Uniformly for $t\ge1/M$ and
$\theta$ in the fixed finite set $\Theta$,
\[
 \log\Gamma((t+\theta)/2)
      =\frac t2\log(t/2)-\frac t2+O(\log(2+t)).
\]
For large $t$ this is Stirling's formula; on the remaining
compact range it follows from continuity. The other gamma
arguments grow proportionally to $n$. This proves
\eqref{eq:uniform-Stirling} even when $t/n\to0$.

\subsection{Differentiation and the infinite tail}

Use Cauchy's estimate on the circle of radius
$\varepsilon=1/(2M)$ around $2rn+t$. The numerator factors
are positive at the real center. If a factor has value $c$
there, its absolute-value ratio on the circle is at most
$1+\varepsilon/c$. Using $1+x\le\exp(x)$ and multiplying
these bounds gives a cost $\exp(O(\log n))$, since the sum of
the reciprocals is $O(\log n)$. The inverse denominator ratios cost
$\exp(O(1))$, since the factors are at least $2rn+t$ and their
reciprocal sum is $O(1)$. Hence, on the bounded scaled range,
\[
 \sup_{|z|=\varepsilon}|R_n(2rn+t+z)|
                    \le n^C R_n(2rn+t)
\]
for a fixed $C$ and sufficiently large $n$.
Homogeneity gives $|W_n(2rn+t+z)|=O_A(n^E)$.
Cauchy's estimate
\[
 |V_n(2rn+t)|\le\varepsilon^{-k}
                  \sup_{|z|=\varepsilon}|T_n(2rn+t+z)|
\]
therefore shows that multiplication and differentiation cost
only a power of $n$. There are $O_A(n)$ terms in the bounded
range, so their absolute sum has $n$th-root limsup at most
$\exp(\max\Phi)$. Here $m,B,r,a$ remain fixed.

For $t\ge An$ with $A$ sufficiently large, every numerator
factor on the circle is at most $3t$, each denominator factor
is at least $t$, and $|W_n|\le C't^E$. Thus
\[
 |V_n(2rn+t)|\le C''\kappa_n3^{mDLn}
                         t^{-(a-mDL)n-a+E}.
\]
Put $q_n=(a-mDL)n+a-E>1$. The odd summation grid has spacing
$2/b$. Including the intervening grid points gives an upper bound
on a grid of spacing $1/b$. A first term and an integral then give
\[
 \sum_{\substack{t\text{ on the odd grid}\\t\ge An}}t^{-q_n}
 \le(An)^{-q_n}+b\frac{(An)^{1-q_n}}{q_n-1}.
\]
Stirling's formula gives the tail $n$th-root bound
\[
 2^aK^m3^{mDL}\ep^{-(a-mDL)}A^{-(a-mDL)}.
\]
The factor $n^{a-mDL}$ from the factorials cancels the factor
$n^{-(a-mDL)}$ from the lower tail endpoint $An$. The bound tends
to zero as $A$ grows because $a>mDL$.
Together with the bounded range this proves
\begin{equation}\label{eq:uncleared-decay}
 \limsup_{\substack{n\to\infty\\n\text{ odd}}}|F_{n,b}|^{1/n}
       \le G:=\exp\!\left(\max_{x\ge0}\Phi(x)\right).
\end{equation}

\subsection{The criterion implies cleared decay}

The function $f$ in \eqref{eq:f} satisfies
$2\Phi'(x)=\log f(x)$. After multiplication by a positive
denominator, $(\log f)'$ has numerator
\[
 2\bigl((a-mDL)x^2+2L(a-mDL)x-mDL(2r)(2r+2)\bigr).
\]
This quadratic has one positive zero. Thus $\log f$ first
decreases and then increases. It starts at $+\infty$ and
tends to $0$ from below, with leading term $-2(a-mDL)/x$.
It has one zero $x_0>0$, where $\Phi$ has its global maximum.
Substituting $\Phi'(x_0)=0$ into \eqref{eq:Phi} yields
\begin{equation}\label{eq:G}
 G=K^m(x_0+2L)^{mDL}2^a
 \left(\frac{(x_0+2r)^{2r}}{(x_0+2r+2)^{2r+2}}\right)^{a/2}.
\end{equation}
If $f(u)<1$, then $x_0<u$. The ratio in parentheses decreases
for $x\ge0$, since its logarithmic derivative is
$-2x/((x+2r)(x+2r+2))$. Using $e_*>\ep$ in \eqref{eq:G}
therefore gives
\[
 (\ep^{a+k}G)^2<U<1.
\]
The prime number theorem and \eqref{eq:uncleared-decay} imply
\begin{equation}\label{eq:cleared-decay}
 \limsup_{\substack{n\to\infty\\n\text{ odd}}}
        |\delta_n^{a+k}F_{n,b}|^{1/n}<1.
\end{equation}
Every fixed integer combination of the cleared forms also
tends exponentially to zero.

\section{Prime dilation and nonvanishing}\label{sec:dilation}

The forms now tend to zero after denominator clearing. We must
ensure that the final rational combination is nonzero infinitely
often. At prime indices, its constant coefficient will survive
a scaling modulo the prime while all beta coefficients vanish.
This is the principle of Lai and Sprang's auxiliary-prime
criterion~\cite[Lemma~2.3]{LS25}; we adapt the dilation calculation
of~\cite[Section~6]{Tcount} to the present odd grids.

Put
\[
 \tau_0=a-E>0,\qquad \tau=\tau_0+k>k.
\]
These exponents describe scaling at prime indices; the common
denominator exponent remains $a+k$.

\begin{proposition}\label{prop:dilation}
For every sufficiently large odd prime $p$,
\begin{align}
 p^\tau\rho_\nu(p)&\in p^\nu\Zp,\label{eq:rho-dilation}\\
 p^\tau q_b(p)&\equiv\ch(p)q_b(1)\pmod p
                    \qquad(b=1,3,\ldots,M).\label{eq:q-dilation}
\end{align}
Here $\Zp$ consists of rationals with denominator prime to $p$.
\end{proposition}

\subsection{The rational-function congruence}

The factors divisible by $p$ will reproduce the seed at $n=1$
after rescaling; the remaining factors contribute units modulo $p$.
For a single grid, $B=1$ and $\Theta=\{1\}$, so
\[
 P_p(pt)=\prod_{j=0}^{Lp-1}\bigl(p(t-2r)+2j+1\bigr).
\]
For an odd prime $p$, the selected indices are exactly
$j=(p-1)/2+\ell p$, $0\le\ell<L$. At these indices,
\[
 p(t-2r)+2j+1=p(t-2r+2\ell+1),
\]
so their product is $p^LP_1(t)$. With several grids, division
by $p$ can change the fraction class. The set $\Theta$ contains
all the classes needed to keep the same mechanism valid.

Now take $p>M$ and larger than the fixed denominator primes.
In a block of $P_p(pt)$ with class $v/d$, a factor is selected
by $p$ when $2dj+v\equiv0\pmod p$. After division by $p$,
its new class $v'/d$ satisfies
\[
 pv'\equiv v\pmod{2d}.
\]
Multiplication by $p$ permutes the odd reduced classes modulo
$2d$. Each block has $L$ selected factors, and together they
give $p^{DL}P_1(t)$. The unselected factors in each block cover
every nonzero residue $L$ times. Wilson's theorem therefore
gives their total unit as $(-1)^{DL}=-1$.

The normalization $\kappa_p$ has valuation $a-mDL$.
Using Wilson's theorem for $(p-1)!$ and Fermat's theorem for
the fixed factors, its unit is
\[
 \kappa_p/p^{a-mDL}\equiv(-1)^{a-mDL}\kappa_1=-\kappa_1\pmod p.
\]
Raising the numerator to odd $m$ cancels the two minus signs.
The selected denominator indices are $h=0,p$, contributing
$p^{2a}[t(t+2)]^a$; the remaining denominator unit is
$(-1)^a=1$. The net valuation is $-a$, so
\begin{equation}\label{eq:T-dilation}
 p^aR_p(pt)\equiv R_1(t),\qquad
 p^{a-E}T_p(pt)\equiv T_1(t)\pmod p.
\end{equation}
The second congruence uses $W_p(pt)=p^E W_1(t)$.

\subsection{Local coefficient extraction}

To extract coefficients, reduction must commute with the local
series expansion. At a selected pole put $t=-2y+z$, where
$y=0,1$. Removing the pole gives
\[
 z^a p^{a-E}T_p(p(-2y+z))\in\Zp[[z]].
\]
After the displayed powers are canceled, every remaining
denominator factor has a unit constant term. Its inverse has
integral series coefficients in $\Zp$, so reduction commutes
with Taylor extraction.

The order-$i$ term from the selected pole is
\[
 \frac{c_{i,py}(p)}{(p(-2y+z)+2py)^i}
                  =p^{-i}c_{i,py}(p)z^{-i}.
\]
After multiplication by $z^ap^{a-E}$, its coefficient of
$z^{a-i}$ is $p^{a-E-i}c_{i,py}(p)$.
Terms from other poles are analytic at $z=0$; after multiplication
by $z^a$ they start at degree $a$ and cannot contribute, since
$i\ge1$. Comparing coefficients in \eqref{eq:T-dilation} gives
\[
 p^{a-E-i}c_{i,py}(p)\equiv c_{i,y}(1)\pmod p.
\]
Now multiply both sides by the integer $\binom{i+k-1}{k}$.
With $\nu=i+k$ and $\tau=a-E+k$, we have
$a-E-i=\tau-\nu$. Thus
\begin{equation}\label{eq:selected-coefficients}
 p^{\tau-\nu}A_{\nu,py}(p)\equiv A_{\nu,y}(1)\pmod p.
\end{equation}

At a nonselected pole $-2h$, $1\le h\le p-1$, all other
denominator factors are units. The numerator contains $mDL$
constant factors divisible by $p$, so its degree-$j$
coefficient has valuation at least $mDL-j$.
Multiplication by $\kappa_p$ adds $a-mDL$. The remaining denominator
series has integral coefficients, so the order-$i$ coefficient
of $R_p$ has valuation at least $i$.
Multiplication by the integer polynomial $W_p$ preserves this
bound: its degree-$j$ Taylor coefficient multiplies an
order-$(i+j)$ coefficient. Differentiation gives
\begin{equation}\label{eq:other-coefficients}
 v_p(A_{\nu,h}(p))\ge\nu-k\qquad(1\le h\le p-1).
\end{equation}
The estimate for a numerator coefficient remains valid when
$j>mDL$, when its lower bound is negative.
Equations~\eqref{eq:selected-coefficients}--\eqref{eq:other-coefficients}
imply \eqref{eq:rho-dilation}.

\subsection{The surviving rational constant}

Multiply \eqref{eq:q} at $n=p$ by $p^\tau$ and take $p>2M$.
Every finite-sum denominator $j<2bp$ is less than $p^2$.
At nonselected poles, even the terms with $p\mid j$ have
valuation at least $\tau-k>0$.
At selected poles, \eqref{eq:selected-coefficients} gives valuation
at least $\nu>0$ whenever $p\nmid j$.

Only $h=p$ and $j=pj'$ survive, with $1\le j'<2b$ odd.
The pole $h=0$ has an empty finite sum. Since $p$ is odd,
$(-1)^p=-1$ and $\ch(pj')=\ch(p)\ch(j')$.
Using \eqref{eq:selected-coefficients}, the surviving sum is
$\ch(p)$ times the seed constant formula.
This proves \eqref{eq:q-dilation} and Proposition~\ref{prop:dilation}.

\section{The irrationality contradiction}\label{sec:contradiction}

We prove Proposition~\ref{prop:criterion}. Suppose that at most
$B-1$ of the beta values in \eqref{eq:forms} are irrational.
Choose $B-1$ distinct even indices
$\nu_1<\cdots<\nu_{B-1}$ containing all possible irrational
indices, adding other indices if necessary. There are enough
choices because $a>mDL\ge3B$.

The coefficients $c_j$ have already fixed the common multiplier
$W_n$ and its seed vector. We now choose weights on the $B$
forms to cancel the possible irrational values.
Following the coefficient-elimination framework
of~\cite[Section~5]{LY20}, choose fixed integer weights $w_b$
by the signed maximal minors of the matrix whose columns are
\[
 (1^{\nu_j},3^{\nu_j},\ldots,M^{\nu_j})^{\mathsf T},
 \qquad 1\le j\le B-1.
\]
They satisfy
\[
 \sum_{\substack{1\le b\le M\\b\text{ odd}}}w_b b^{\nu_j}=0,
 \qquad w_M\ne0.
\]
To see that the last minor is nonzero, regard it as a generalized
Vandermonde determinant at
$1^2,3^2,\ldots,(M-2)^2$ with exponents $\nu_j/2$.
A vanishing determinant would give a nonzero polynomial with
at most $B-1$ monomials and $B-1$ distinct positive roots.
A polynomial with $q$ monomials has at most $q-1$ such roots:
factor out its smallest power and apply Rolle's theorem
inductively to its derivative. This proves nonsingularity.
For $B=1$, take $w_1=1$.

Set
\[
 H_n=\sum_{\substack{1\le b\le M\\b\text{ odd}}}w_bF_{n,b},
 \qquad
 q_w(n)=\sum_{\substack{1\le b\le M\\b\text{ odd}}}w_bq_b(n).
\]
The possible irrational coefficients cancel at every $n$, so
$H_n$ is rational under the assumption. The seed choice
\eqref{eq:seed-target} gives $q_w(1)=w_M\eta\ne0$.
Let $D_0$ be a positive common denominator of the remaining
rational beta values. Proposition~\ref{prop:denominators} and
\eqref{eq:cleared-decay} give
\begin{equation}\label{eq:integers}
 D_0\delta_n^{a+k}H_n\in\Z,\qquad
 D_0\delta_n^{a+k}H_n\longrightarrow0
                 \quad(n\to\infty,\ n\text{ odd}).
\end{equation}

Exclude the finitely many primes dividing $D_0$ or the numerator
or denominator of $q_w(1)$. By Proposition~\ref{prop:dilation},
for every remaining sufficiently large prime,
\[
 p^\tau q_w(p)\equiv\ch(p)q_w(1)\not\equiv0\pmod p.
\]
Every remaining beta term of $p^\tau H_p$ is divisible by $p$
in $\Zp$, by \eqref{eq:rho-dilation} and the assumed rationality.
Hence $H_p\ne0$ for infinitely many primes.
Equation~\eqref{eq:integers} gives infinitely many nonzero
integers tending to zero, a contradiction.

\section{Choosing the endpoints}\label{sec:endpoints}

\subsection{A uniform choice for every count}

For fixed $B,r,u$ and $e_*$, the numerator contribution to
$\tfrac12\log U$ in \eqref{eq:U} is proportional to $m$.
Differentiation adds the denominator cost $(m-1)\log e_*$.
Put $a_B=C_B-1$. We take the pole order $a=ma_B$ to offset
both costs. Its endpoint is
$a+m-1=m(a_B+1)-1=C_Bm-1$, linear in $m$.
The following estimates show that this scale suffices.

Take $r=2$, $L=5$, $u=1/100$, $e_0=68/25$ and $a=ma_B$.
Every denominator $d$ is odd, so its prime divisors are at
least $3$ and $\lceil5/(p-1)\rceil\le3$. Consequently
\begin{equation}\label{eq:K-bound}
 A_d=(2d)^5\prod_{p\mid d}p^{\lceil5/(p-1)\rceil}
       \le2^5d^8,\qquad
 K\le2^{5D}M^{8D}.
\end{equation}
We have $a_B\ge18D>5D$. The exact rational inequality
\begin{equation}\label{eq:f18}
 1001\left(\frac{401}{601}\right)^{18}<1
\end{equation}
therefore gives
\[
 f(u)\le
 \left[1001\left(\frac{401}{601}\right)^{18}\right]^{mD}<1.
\]

Put $A=\log(27/(4e_0))$. The exponential series gives
$163/60<\ep<68/25$. The following exact comparisons control
the numerator growth and the decay gained from $a$:
\begin{align}
 \frac{1001}{50}&<\left(\frac{163}{60}\right)^3,
       &\log(20.02)&<3,\label{eq:log20}\\
 4^{10}e_0^{19}&<27^{10},
       &A&>\frac9{10},\label{eq:slope}\\
 e_0&<\sum_{j=0}^5\frac{(11/10)^j}{j!},
       &\log e_0&<\frac{11}{10}.\label{eq:log-e0}
\end{align}
For \eqref{eq:slope}, the rational comparison implies
$10A>9\log e_0>9$.

Using \eqref{eq:U} and \eqref{eq:K-bound},
\begin{align*}
 \frac12\log U
 &=m\bigl(\log K+5D\log(10.01)-Aa_B\bigr)
                                      +(m-1)\log e_0\\
 &<m\left(15D+8D\log M-\frac9{10}a_B\right)
                                      +\frac{11}{10}(m-1).
\end{align*}
Definition~\eqref{eq:closed-endpoint} gives
$a_B\ge18D+(80/9)D\log M$.
The coefficient $80/9$ cancels the logarithmic cost because
$(9/10)(80/9)=8$. The constant $18$ leaves a margin of
$(6/5)mD$, since $(9/10)18-15=6/5$. Because $D\ge1$, this
absorbs the derivative cost $(11/10)(m-1)$. Indeed,
\[
 \frac12\log U
 <-\frac65mD+\frac{11}{10}(m-1)
 \le-\frac m{10}-\frac{11}{10}<0.
\]
These choices give the coefficients $9$ and $40/9$ in
\eqref{eq:closed-endpoint}; the factor $2$ ensures that
$a_B=C_B-1$ is even.
Proposition~\ref{prop:criterion} proves Theorem~\ref{thm:intervals}.
At $B=1$, we have $D_1=1$, $a_1=18$ and $C_1=19$, giving
Theorem~\ref{thm:one}.

\subsection{Sharper individual intervals}\label{sec:finite-endpoints}

For the individual intervals below, use the tighter rational upper bound
\begin{equation}\label{eq:e-tight}
 e_*=\sum_{j=0}^{20}\frac1{j!}+\frac1{20\cdot20!}>\ep.
\end{equation}
The tail bound follows by replacing all subsequent factorial
ratios by a geometric series.

The following choices satisfy $a>mDL$ and the two rational
inequalities in Proposition~\ref{prop:criterion}.
All rows use $r=2$, the bound \eqref{eq:e-tight}, and
$u=t/10^{12}$ with the integer $t$ shown.
The endpoint is $s=a+m-1$.
\begin{center}
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$m$&$B$&$a$&$s$&$t$&$U$ (approx.)\\
\midrule
1&2&70&70&779643543&0.09965\\
1&3&186&186&209514585&0.03463\\
1&4&360&360&132973689&0.96654\\
1&5&554&554&73388877&0.16375\\
1&10&2794&2794&11811809&0.26283\\
3&1&52&54&8990232707&0.49983\\
5&1&88&92&8058760219&0.10513\\
7&1&122&128&8645692609&0.84652\\
19&1&334&352&8128616097&0.10743\\
19&2&1326&1344&802179083&0.58430\\
19&3&3520&3538&218654559&0.08821\\
99&1&1740&1838&8139253515&0.07226\\
\bottomrule
\end{tabular}
\end{center}
The decimals illustrate the margins; all comparisons are exact
over $\Q$. These rows prove the individual intervals in the
introduction. For example, $m=19$, $B=2$ gives two irrational
values among $\beta(20),\beta(22),\ldots,\beta(1344)$.
The accompanying endpoint file contains $21$ certificates in
total, including additional choices for counts $4$, $5$ and $10$.

\appendix
\section{Exact checks and audit scope}\label{app:checks}

\subsection{The identities and endpoint certificates}

The finite checks compare the proof's formulas with separate exact
calculations. They supplement the arguments for arbitrary parameters;
the proof does not extrapolate from the checked cases.

For example, Gram entries can be calculated either from partial
fractions or from moments of the positive weight. With each
$\alpha=v/d$ reduced, put
\[
 \Delta=\prod_{v/d\in\Lambda}d^2,\qquad
 P_*(x)=\prod_{v/d\in\Lambda\setminus\mathcal A}(d^2x+v^2).
\]
Then
\[
 \frac{\prod_{\alpha\in\Lambda}(x+\alpha^2)}{Q(x)}
                           =\frac{P_*(x)}{\Delta}.
\]
The elementary beta integral gives, for $0\le j<a$,
\begin{equation}\label{eq:moments}
 \frac1{2\pi}\int_{-\infty}^{\infty}
       \frac{y^{2j}}{(1+y^2)^a}\,dy
 =\frac{(2j)!(2a-2j-2)!}
        {2^{2a-1}j!(a-j-1)!(a-1)!}.
\end{equation}
Thus $\mathcal M_{b,j}/\kappa_1$ is $\sigma/\Delta^m$ times the
moment functional in \eqref{eq:moments} applied to
$P_*^m h_bh_j$. Its degree is at most
$m(D(L+1)/2-1)<a$, so every required moment converges.

The structural checker uses nine seed cases with $m\in\{1,3,5\}$,
$B\in\{1,2,3,4\}$ and $r\in\{1,2\}$, and nine prime cases
with $3\le p\le17$. The complete parameter lists are in the
accompanying results file. These checks use $a=mDL+1$ to keep
the arithmetic small; decay is checked separately at the claimed
endpoints.
\begin{center}
\begin{tabular}{@{}lr@{}}
\toprule
Exact check&Number passed\\
\midrule
Differentiated-kernel evaluations&57\\
Gram entries, residues versus moments&49\\
Positive leading principal minors&19\\
Integer seed-vector identities&9\\
Rational-function reconstructions&54\\
Reflection identities&1308\\
Differentiated grid zeros&332\\
Grouped integrality&4516\\
Selected-pole congruences&404\\
Other-pole valuation bounds&1940\\
Constant congruences&19\\
Beta-coefficient valuation bounds&202\\
\midrule
Total&8909\\
\bottomrule
\end{tabular}
\end{center}

Run \path{checks/checks.py} for these identities.
Run \path{checks/endpoints.py} for the $21$ individual interval
certificates, the six uniform parameter choices recorded in its
output, and the rational comparisons in
Section~\ref{sec:endpoints} and Appendix~\ref{app:optimization}.
Floating point locates rational trial values of $u$; the inequalities
are then checked exactly over $\Q$.
The separate program \path{checks/worked_example.py} checks the
two-grid example in Section~\ref{sec:worked-gram}.
All three programs use only the Python standard library and should
be run without \texttt{-O}, since their assertions perform the checks.

\subsection{Independent audit}

An independent mathematical audit reported on 6 November 2026
found no substantive gap in the underlying plain-text proof,
identified by its hash in the accompanying audit record.
The audit covered the general Gram construction, denominator
clearing, decay, prime dilation, coefficient elimination and
uniform endpoints. It independently reproduced all $8909$
structural checks, all $21$ endpoint certificates, the six uniform
parameter records and the seven integer-$r$ comparisons in
Appendix~\ref{app:optimization}, without running or importing
the supplied programs.

The audit concerns the underlying proof and its certificates.
The subsequent typeset exposition, including the worked example,
was checked separately. The audit was not formal verification.

\section{The one-value endpoint multiplier}\label{app:optimization}

The endpoint $19m-1$ can be sharpened slightly. We first give
an explicit refinement and then compare its multiplier with
the transition of the decay estimate.

\subsection{A sharper uniform bound}

\begin{proposition}\label{prop:one-sharp}
For every positive odd integer $m$, put
\begin{equation}\label{eq:one-endpoint}
 s(m)=m-1+2\left\lceil\frac{879m-50}{100}\right\rceil<18.58m.
\end{equation}
At least one of $\beta(m+1),\beta(m+3),\ldots,\beta(s(m))$
is irrational.
\end{proposition}

\begin{proof}
For $B=1$, put
\[
 a=2\left\lceil\frac{879m-50}{100}\right\rceil.
\]
Then $a\ge(879/50)m-1$ and $a/m\ge52/3$.
Indeed, $m=1$ gives $a=18$, $m=3$ gives $a=52$, and
$m\ge5$ gives $a/m\ge879/50-1/5>52/3$.
With $r=2$ and $u=1/100$, the comparison
\begin{equation}\label{eq:f-sharp}
 1001^3\left(\frac{401}{601}\right)^{52}<1
\end{equation}
implies $f(u)<1$ for every $m$.

With $e_*$ as in \eqref{eq:e-tight}, put
$A_*=\log(27/(4e_*))$ and $C=5\log(20.02)$.
Then
\begin{align*}
 \frac12\log U
 &=mC-A_*a+(m-1)\log e_*\\
 &\le m\left(C+\log e_*-\frac{879}{50}A_*\right)
                                      +A_*-\log e_*.
\end{align*}
Both terms on the last line are negative. For the first,
take logarithms of the exact rational comparison
\begin{equation}\label{eq:sharp-U}
 e_*^{929}2^{250}
       \left(\frac{1001}{100}\right)^{250}
       \left(\frac4{27}\right)^{879}<1.
\end{equation}
For the second, use $27/4<(163/60)^2<e_*^2$.
The criterion gives the stated interval. Finally,
$\lceil x\rceil<x+1$ gives $s(m)<18.58m$.
\end{proof}

\subsection{The limiting multiplier}

The multiplier $18.58$ comes from a rational estimate close
to the transition of the decay bound. The limiting profile
also explains the choice $r=2$.

For $B=1$, write $\mu=a/m$ and $y=x/2$. Since $D=1$,
$K=2^L$ and $k=m-1$, the profile in \eqref{eq:Phi} satisfies
the exact identity
\begin{equation}\label{eq:finite-profile}
 a+k+\Phi(2y)=m\Psi_r(\mu,y)-1,
\end{equation}
where
\begin{equation}\label{eq:limiting-profile}
 \begin{split}
 \Psi_r(\mu,y)={}&\mu+1+2L\log2
       +(y+L)\log(y+L)-y\log y\\
 &-\mu\bigl((y+r+1)\log(y+r+1)
                         -(y+r)\log(y+r)\bigr),
 \qquad L=2r+1.
 \end{split}
\end{equation}
The constant $+1$ in $\Psi_r$ comes from the additional denominator cost of
$m-1$ derivatives; the final $-1$ in \eqref{eq:finite-profile}
accounts for the difference between $m-1$ and $m$.
Taking the maximum gives
$\log(\ep^{a+k}G)=m\max_{y\ge0}\Psi_r(\mu,y)-1$.
After division by $m$, the correction is $-1/m$ and vanishes
in the limit. Decay in the limiting profile corresponds to
$\max_{y\ge0}\Psi_r(\mu,y)<0$.
For $r=2$, numerical solution of
$\Psi_r=0$ and $\partial\Psi_r/\partial y=0$ gives
\[
 \mu\approx17.5722528999,\qquad y\approx0.004075478609.
\]
Since the endpoint is $a+m-1$, the corresponding limiting
multiplier is approximately $18.5722528999$.
These decimals locate the transition; Proposition~\ref{prop:one-sharp}
proves the uniform bound $18.58$.

The choice $r=2$ can also be justified against every other
integer $r$ within these estimates. For
$r=1,3,4,5,6,7,8$, the exact comparisons
\begin{equation}\label{eq:r-exclusion}
 \left(\frac{163}{60}\right)^{18}
 2^{2L}L^L
 \left(\frac{r^r}{(r+1)^{r+1}}\right)^{18}>1
\end{equation}
give $\Psi_r(18,0)>1$, since $163/60<\ep$. Thus, at $a=18m$,
the logarithmic bound already satisfies
\[
 m\Psi_r(18,0)-1>m-1\ge0.
\]
It cannot give decay, even with the finite-$m$ saving of $1$.
It also fails for smaller $a$, because the coefficient of $a$
in that profile is
$1+\log(r^r/(r+1)^{r+1})<0$.
For $r\ge9$, the degree condition $a>m(2r+1)\ge19m$
itself excludes $a\le18m$.

Thus $r=2$ is the only integer choice that can
reach this scale with the present factorial normalization
and absolute-value decay estimate. The program
\path{checks/optimization.py} reproduces the numerical
transition; \path{checks/endpoints.py} proves
\eqref{eq:r-exclusion} over $\Q$.

\end{document}